\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,enumitem}
\usepackage{tikz,fancyhdr}
\usepackage[colorlinks=true,linkcolor=black,citecolor=teal!55!black,urlcolor=teal!55!black]{hyperref}
\hypersetup{pdfauthor={Tobias M\"omke},pdftitle={A polynomial-time algorithm for 4-restricted 2-matchings and 2-factors}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\C}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\ee}{\mathbf e}
\newcommand{\word}[1]{\mathtt{#1}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist{itemsep=2pt,topsep=5pt,parsep=0pt}
\title{\vspace{-9mm}\bfseries\Large A polynomial-time algorithm for\\[2pt] 4-restricted 2-matchings and 2-factors}
\author{Tobias M\"omke\\[2pt]
\small Department of Computer Science, University of Augsburg, Germany\\[-1pt]
\small\href{mailto:moemke@informatik.uni-augsburg.de}{\texttt{moemke@informatik.uni-augsburg.de}}}
\date{}
\begin{document}
\maketitle
\vspace{-8mm}
\begin{abstract}
We give a deterministic polynomial-time algorithm for finding a maximum-cardinality simple 2-matching without triangles or squares in a general graph. It also finds a 2-factor in which every cycle has length at least five or decides that none exists. This settles a conjecture of Cunningham and completes the complexity classification of both problems by minimum cycle length.

More generally, we allow any prescribed family of forbidden triangles and squares and degree bounds in $\{0,1,2\}$. In a minimal family preventing a factor of prescribed degrees, join cycles that share an edge. We prove that in each component three vertices suffice to meet every edge. This gives a polynomial-size LP for deciding whether a matching with two missing incidences can be augmented. We also obtain algorithms for arbitrary lists of allowed degrees in $\{0,1,2\}$ and for maximizing separable concave rewards subject to interval degree bounds. The main matching and factor theorem is formalized in Lean~4.
\end{abstract}

\section{Introduction}

A 2-factor of a graph $G=(V,E)$ is a collection of vertex-disjoint cycles covering $V$. If we also allow paths and isolated vertices, we obtain a simple 2-matching. We call either object \emph{$k$-restricted} if each of its cycles has length greater than $k$. A 2-matching on $n=|V|$ vertices has at most $n$ edges, with equality precisely for a 2-factor.

Increasing $k$ gives successively stronger relaxations of the Hamiltonian cycle problem. For $\lfloor n/2\rfloor\le k<n$, a $k$-restricted 2-factor is a Hamiltonian cycle. This hierarchy goes back to Fisher, Nemhauser and Wolsey~\cite{FNW} in their work on maximum-weight Hamiltonian circuits. Cornu\'ejols and Pulleyblank~\cite[Section~5]{CP} formulated the corresponding optimization problem for simple 2-matchings.

We resolve the case $k=4$. Cunningham~\cite[pp.~527--530]{Cun} conjectured that the degree vectors of 4-restricted 2-matchings form a jump system and predicted polynomial-time solvability for restricted factors at $k=4$. Kobayashi, Szab\'o and Takazawa~\cite{KST} proved the jump-system assertion and stated the algorithmic conjecture for a largest 4-restricted 2-matching. We use this property to settle the algorithmic conjecture.

We work with a finite simple undirected graph $G=(V,E)$ and any family $\C$ of triangles and squares in $G$. Put $m=|E|$. An edge set $M$ is \emph{admissible} if it contains no member of $\C$. We identify a cycle with its edge set, so a square may have a chord in $G$. Write $d_M(v)=|M\cap\delta(v)|$, where $\delta(v)$ is the set of edges incident to $v$. Given $b\in\{0,1,2\}^V$, a $b$-matching satisfies $d_M\le b$, and a $b$-factor satisfies $d_M=b$.

\begin{theorem}\label{th:main}
Let $G$ be a simple undirected graph, $\C$ any family of triangles and squares in $G$, and $b\in\{0,1,2\}^V$. In deterministic polynomial time we can find a maximum-cardinality admissible $b$-matching. We can also find an admissible $b$-factor or decide that none exists.
\end{theorem}

For $b\equiv 2$, forbidding all triangles and squares gives the two 4-restricted problems. Forbidding just the squares allows triangles. Both choices permit arbitrary overlaps among the forbidden cycles. Theorem~\ref{th:main}, including a polynomial time bound on a deterministic multitape Turing machine, is formalized in Lean~4~\cite{Lean}. Section~\ref{sec:lean} gives the precise scope of the formalization.

\paragraph{The complexity classification.}
For a fixed finite set $F\subseteq\{3,4,\ldots\}$, forbid every cycle whose length belongs to $F$. Table~\ref{tab:classification} gives the classification in general graphs. For the cutoff $F=\{3,\ldots,k\}$, the last polynomial case is $k=4$ for cardinality and factor existence and $k=3$ for weight optimization, unless $\mathrm{P}=\mathrm{NP}$.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
& \multicolumn{2}{c}{Unweighted} & Arbitrary edge weights\\
\cmidrule(lr){2-3}\cmidrule(l){4-4}
Forbidden lengths $F$ & Largest 2-matching & 2-factor existence & Both problems\\
\midrule
$\varnothing$ & P & P & P\\
$\{3\}$ & P & P & P\\
$\{4\}$ & $\mathrm{P}^{*}$ & $\mathrm{P}^{*}$ & NP-hard\\
$\{3,4\}$ & $\mathrm{P}^{*}$ & $\mathrm{P}^{*}$ & NP-hard\\
$F\not\subseteq\{3,4\}$ & NP-hard & NP-complete & NP-hard\\
\bottomrule
\end{tabular*}
\caption{Complexity for a fixed finite set of forbidden lengths. Stars mark the cases settled by Theorem~\ref{th:main}. The last column concerns maximum-weight 2-matchings and maximum-weight 2-factors with rational edge weights.}
\label{tab:classification}
\end{table}

For $F=\varnothing$ we can use Tutte's reduction~\cite{Tutte} and Edmonds' matching algorithm~\cite{Edm}. Hartvigsen~\cite[p.~127, Proposition~3.4 and Theorem~3.2]{Har84} solved the triangle-free cardinality problem in his thesis. He later gave a different algorithm and a characterization of the graphs admitting a triangle-free 2-factor~\cite{Har24}.

Papadimitriou proved NP-completeness of 5-restricted 2-factor existence. His proof appears in Cornu\'ejols and Pulleyblank~\cite[Theorem~5.1]{CP}. Hell, Kirkpatrick, Kratochv\'{\i}l and K\v{r}\'{\i}\v{z}~\cite{HKKK} proved NP-hardness whenever $F$ contains a length of at least five. We can check a proposed factor in polynomial time. Testing whether the restricted optimum is $n$ transfers the hardness to the cardinality problem. For each fixed cutoff $k\ge 5$, hardness holds even on subcubic graphs~\cite[Section~6]{HL}, and the cardinality problem is APX-hard~\cite[Theorem~3]{NT}.

For arbitrary rational weights, both triangle-free problems admit strongly polynomial algorithms~\cite[Corollary~2]{M}. Cunningham~\cite[p.~528]{Cun} credits Vornberger~\cite{Vor} with NP-hardness for $k=4$ in the weighted case. Kir\'aly~\cite[Theorem~7 and p.~6]{Kir09} gives bipartite reductions for both weighted problems. B\'erczi and Kobayashi~\cite{BK} prove hardness even on cubic planar bipartite graphs. As these graphs are triangle-free, this gives both square cases in Table~\ref{tab:classification}. For the last row, unit weights suffice when the factor algorithm must report infeasibility.

\paragraph{Further results.}
We can prescribe an arbitrary set of allowed degrees at each vertex, including the choice between zero and two. Thus we can decide whether disjoint admissible cycles cover a specified subset of vertices. For interval bounds on the degrees we can maximize a sum of rational-valued concave functions of the individual degrees in strongly polynomial time. This includes signed edge weights of the form $w_{uv}=p_u+p_v$ and prizes for covering vertices. We prove these results in Section~\ref{sec:degrees}.

\paragraph{Previous algorithms for $k=4$.}
For bipartite graphs Hartvigsen announced an algorithm for square-free 2-factors~\cite{Har99} and later gave a full algorithm for maximum square-free 2-matchings~\cite{Har}. Kir\'aly~\cite{Kir01} proved a min--max theorem. The results of Makai~\cite{Mak} and Pap~\cite{Pap} allow a prescribed list of squares. On subcubic graphs B\'erczi and V\'egh~\cite{BV} and Hartvigsen and Li~\cite[Section~5]{HL} allowed any prescribed family of triangles and squares.

Nam~\cite{Nam} solved the square-free problem when the squares of the input graph are vertex-disjoint, as described in~\cite[Section~1]{IKT}. Iwamasa, Kobayashi and Takazawa~\cite[Theorem~17]{IKT} gave an exact algorithm when the components of the prescribed family under edge sharing have bounded order. They represent each component by the degree vectors it admits and use the algorithm of Kazda, Kolmogorov and Rol\'{\i}nek~\cite{KKR} for Boolean edge constraint satisfaction. Our algorithm allows components of unbounded order.

Noguchi and Terao~\cite[Theorem~5]{NT} gave a polynomial-time approximation scheme for the cardinality problem with prescribed forbidden triangles and squares. For fixed $\varepsilon>0$ the guarantee cannot distinguish optima $n$ and $n-1$ for large $n$. We use their single-edge exchanges to decide when we can gain one edge.

\paragraph{From a matching to a factor.}
Cunningham~\cite[pp.~527--528]{Cun} cites Russell's augmenting-path theorem~\cite{Rus} as motivation for his conjecture. We start from the reduction to factor queries~\cite[Lemma~11]{IKT} and need only targets two units of degree above the current matching.

Let $\ee_v$ be the unit vector at $v$ and put $x(U)=\sum_{v\in U}x(v)$. The degree exchange theorem implies that if an admissible $b$-matching $M$ is not maximum, then some $a=d_M+\ee_s+\ee_t\le b$ admits a factor avoiding $\C$. The two vertices may coincide. We try all pairs. Writing $b$ for this target, we have
\begin{equation}\label{eq:near}
             b(V)-2|M|=2.
\end{equation}
If an admissible $b$-factor exists, we can exchange one edge at a time, keeping the cardinality fixed, until we can insert one edge. Figure~\ref{fig:augmentation} shows why an exchange can be necessary. The proof of Lemma~\ref{lem:path} uses the unknown factor to choose the exchanges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round,
     used/.style={draw=teal!80!black,line width=1.35pt},
     unused/.style={draw=black!48,line width=.70pt,dash pattern=on 2pt off 2pt},
     dot/.style={circle,fill=black,inner sep=1.65pt},
     gap/.style={circle,fill=white,draw=black,line width=.95pt,inner sep=2.3pt}]
\foreach \stage/\offset in {0/0,1/5,2/10}{
  \begin{scope}[xshift=\offset cm]
    \coordinate (u) at (-1.12,.60);
    \coordinate (r) at (0,1.10);
    \coordinate (w) at (1.12,.60);
    \coordinate (x) at (1.12,-.60);
    \coordinate (s) at (0,-1.10);
    \coordinate (v) at (-1.12,-.60);
    \draw[used] (u)--(r)--(w) (v)--(s)--(x);
    \ifnum\stage=0
      \draw[used] (w)--(v);
      \draw[unused] (u)--(v) (w)--(x);
    \else
      \draw[used] (u)--(v);
      \draw[unused] (w)--(v);
      \ifnum\stage=1 \draw[unused] (w)--(x);
      \else \draw[used] (w)--(x);\fi
    \fi
    \foreach \pt in {u,v,r,s,w,x}\node[dot] at (\pt) {};
    \ifnum\stage=0 \node[gap] at (u) {};\node[gap] at (x) {};\fi
    \ifnum\stage=1 \node[gap] at (w) {};\node[gap] at (x) {};\fi
    \foreach \pt/\pos in {u/left,v/left,w/right,x/right}
       \node[\pos,inner sep=4pt] at (\pt) {$\pt$};
  \end{scope}
}
\draw[->,semithick] (1.78,0)--node[above] {$-vw+uv$} (3.22,0);
\draw[->,semithick] (6.78,0)--node[above] {$+wx$} (8.22,0);
\end{tikzpicture}
\caption{From a 2-matching to a 2-factor. Solid edges are selected and open vertices lack one incidence. Initially the two deficient vertices are nonadjacent. Inserting $uv$ alone would close a square. Deleting $vw$ in the same move leaves $w$ and $x$ deficient, and $wx$ completes a six-cycle.}
\label{fig:augmentation}
\end{figure}

We keep a table for each set of at most six vertices. Its entries specify the two missing units of degree and the selected edges at these vertices. We allow a move if it passes a consistency check on bounded sets of additional vertices. The old entries used for different checks may come from different matchings. In fact they need not come from any matching.

\paragraph{Why the test suffices.}
In the weighted triangle-free problem, one can discard triangles as long as the remaining constraints preserve the optimum~\cite[p.~6]{M}. Here we fix the target degrees. If no admissible $b$-factor exists, we discard cycles as long as there is still no factor. We do this only in the proof. We show that each remaining component under edge sharing either has at most four vertices or has two vertices meeting every edge. Thus we can read all the selected edges of a component from at most three stars, even when it contains arbitrarily many cycles.

We use one local constraint per component and one per vertex. The parity theorem for edge systems~\cite[Theorem~10]{M} gives a dual certificate for optimality of $M$ with a tight inequality at each such constraint. It also has parity inequalities, each of which counts an odd number of true tests. At $M$ exactly one test per inequality is true. We only keep the assertion that no two are true together. A move changes a bounded number of local constraints. Within them the number of true tests in each inequality keeps its parity, so it cannot decrease from zero or one. Dual tightness forces equality for a cardinality-preserving move and rules out the final insertion. The proof uses two tests at a time, which accounts for the six stars.

\paragraph{Recovering a factor.}
A positive answer from the tables or the LP in Section~\ref{sec:algorithm} need not give us an exchange sequence. We keep $M$ while deleting dispensable edges outside it. Every surviving edge outside $M$ is now mandatory. We use one bit per edge of $M$. Each degree constraint involves at most two bits. If two incident edges of $M$ can both be selected, both are forced at their common vertex. Thus on any forbidden cycle that a degree completion can select, the undecided edges form a matching. One clause of size at most two suffices per cycle. Section~\ref{sec:recovery} gives the construction.

Section~\ref{sec:refinements} shows how to test all pairs $s,t$ in one call and how to reduce the number of calls during recovery. It also gives an alternative LP for one augmentation. Its distributions use at most nine stars at a time.

\section{Degree vectors and exchanges}\label{sec:exchange}

We use the same move to prove the existence of a short augmentation and the exchange property of degree vectors. Let $L,O$ be two admissible $b$-matchings. Following Noguchi and Terao~\cite[Section~3.1, equation~(1)]{NT}, put
\[
  \Phi_O(L)=|L\cap O|+\bigl|\{v:d_{L\cap O}(v)=2\}\bigr|\le 2|O|\le 2n.
\]
The second term allows us to make progress even when we have to delete an edge of $O$.

\begin{lemma}[Single-edge exchanges, after Noguchi and Terao~{\cite[Lemma~6]{NT}}]\label{lem:path}
If $d_L(u)<d_O(u)$, some $uv\in O\setminus L$ permits one of the following moves within the admissible $b$-matchings.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Insert $uv$ with $d_L(v)<d_O(v)$.
\item Replace $vw$ by $uv$ on distinct vertices $u,v,w$, strictly increasing $\Phi_O$.
\end{enumerate}
In particular, under~\eqref{eq:near}, if an admissible $b$-factor exists we can start at $M$ and make at most $2n$ replacements followed by one insertion to obtain a factor.
\end{lemma}
\begin{proof}
Let $X$ be the nonempty set of edges of $O\setminus L$ at $u$. Suppose some $uv\in X$ creates no forbidden cycle. Insert it if $d_L(v)<d_O(v)$. If $d_L(v)\ge d_O(v)$, there is an edge $vw\in L\setminus O$ since $uv\notin L$. Replace $vw$ by $uv$. We gain one common edge without losing any.

Suppose every edge in $X$ closes a forbidden cycle. Then $d_L(u)=1$ and $d_O(u)=2$. Along the path $u=p_0,p_1,\ldots$ of $L$, each candidate is $up_j$ with $j=2$ or $3$. Replacing $p_{j-1}p_j$ by $up_j$ breaks the only new cycle. If any such predecessor edge lies outside $O$, this replacement gains a common edge without losing any. Otherwise the two candidates cannot both occur, as $p_2$ would have at least three edges in $O$. Hence $up_1\in O$. The unique candidate cannot be $up_2$, since $O$ would contain the forbidden triangle. Thus $up_3,p_2p_3\in O$ and $p_1p_2\notin O$. The replacement keeps $|L\cap O|$ fixed. The common degree at $u$ rises to two, at $p_2$ it drops from one to zero, and at $p_3$ it is unchanged. This increases $\Phi_O$ by one.

For the last assertion take $O$ to be an admissible $b$-factor. While the deficit is two we can choose a deficient $u$. The potential bounds the number of replacements, and an insertion fills both missing incidences.
\end{proof}

A \emph{step} from $x$ toward $y$ is a signed unit vector $s$ with $\|x+s-y\|_1=\|x-y\|_1-1$. Bouchet and Cunningham~\cite{BC} introduced jump systems. We use the following simultaneous exchange property.

\begin{theorem}[Degree exchange]\label{th:exchange}
Let $J$ consist of the degree vectors of admissible $b$-matchings. For $x,y\in J$ and a step $s$ from $x$ toward $y$, there is a step $t$ from $x+s$ toward $y$ with
\begin{equation}\label{eq:exc}
                x+s+t,\ y-s-t\in J.
\end{equation}
\end{theorem}

Triangles and squares are 2-regular complete multipartite graphs. Thus the jump-system property follows from the degree theorem of Kobayashi, Szab\'o and Takazawa~\cite[Proposition~3.1]{KST} in the prescribed-family form of Iwamasa, Kobayashi and Takazawa~\cite[Theorem~9 and Remark~10]{IKT}. For the earlier case of lists of forbidden $K_{t+1}$ and $K_{t,t}$ in $t$-matchings, B\'erczi and V\'egh~\cite[p.~3 of the technical report]{BV} credit Szab\'o's thesis~\cite{Sza}. All degree sums are even. Geelen's simultaneous exchange lemma, proved in Murota~\cite[Lemma~2.1]{Mur}, therefore gives~\eqref{eq:exc}. We include a direct proof from Lemma~\ref{lem:path}.

\begin{proof}
First we obtain $x+s+t\in J$. Choose $M,O$ with $d_M=x$ and $d_O=y$. Keep $z=x+s$ fixed and maintain an admissible $b$-matching $L$ and a vertex $u$ satisfying
\[
                            z=d_L+\ee_u.
\]
For $s=\ee_u$ start with $L=M$. For $s=-\ee_v$ delete an edge $vu\in M\setminus O$ from $M$.

If $d_L(u)\ge y(u)$, then $-\ee_u$ is a step from $z$ toward $y$ and $z-\ee_u=d_L$. Otherwise apply Lemma~\ref{lem:path} at $u$. An insertion gives $z+\ee_v$ with $z(v)=d_L(v)<y(v)$. A replacement gives $z=d_{L-vw+uv}+\ee_w$. Continue with the new matching and $w$ in place of $u$. Each repetition strictly increases the potential.

To obtain both vectors in~\eqref{eq:exc}, write $y-x$ as a set $D$ of $d=\|x-y\|_1$ individually labeled signed units, using just one sign at each coordinate. Call $S\subseteq D$ feasible if adding its units to $x$ gives a vector in $J$. For nested feasible sets, the first part of the proof lets us move from either set toward the other by adding or removing any specified unit of the difference together with one other. Labels allow us to distinguish two steps at the same coordinate.

We argue by induction on the even number $d$. Fix a unit $e\in D$ representing $s$. Let $P$ consist of the $p\in D\setminus\{e\}$ with $\{e,p\}$ feasible and $Q$ of the $q\in D\setminus\{e\}$ with $D\setminus\{e,q\}$ feasible. We need $P\cap Q\ne\varnothing$, which holds for $d=2$.

Suppose $P$ and $Q$ are disjoint. Every nonempty feasible $S$ meets $P$. Indeed, if $e\in S$, start at $\varnothing$ and exchange toward $S$ using $e$. Otherwise induction between $S$ and $D$ gives $q\in Q$ with $S\cup\{e,q\}$ feasible. Exchange from $\varnothing$ toward this set starting with $e$. Its partner belongs to $P$ and cannot be $q$, so it lies in $S$.

Now reduce $D$ to $\varnothing$ two units at a time, starting each removal with a member of $P$. Thus $|P|\ge d/2$. Interchanging $x$ and $y$ gives $|Q|\ge d/2$. This contradicts disjointness since both sets exclude $e$.
\end{proof}

Neither step changes a coordinate on which $x$ and $y$ agree. In particular we can fix any subset of the coordinates to prescribed common values and project onto the others. If $|x(v)-y(v)|\ge2$, the two steps may both change coordinate $v$. This possibility will matter when two triangles share an edge.

For the cardinality objective we need only the following special case of the local optimality criterion of Ando, Fujishige and Naitoh~\cite[Corollary~4.2]{AFN}. We include the short argument.

\begin{lemma}\label{lem:monotone}
If an admissible $b$-matching $M$ is not maximum, there is an admissible $b$-matching with degree vector $d_M+\ee_s+\ee_t$ for some $s,t\in V$, possibly equal.
\end{lemma}
\begin{proof}
Put $x=d_M$. Among the maximum-cardinality solutions choose a degree vector $y$ minimizing $\|y-x\|_1$. If $y_v<x_v$, start an exchange from $y$ toward $x$ with $+\ee_v$. A positive second step improves the cardinality and a negative one preserves it while decreasing the distance. Thus $y\ge x$. As $|M|$ is smaller than the optimum, $y\ne x$ and the difference in degree sums is at least two. Both steps from $x$ toward $y$ are now positive. The vector $x+\ee_s+\ee_t$ provided by~\eqref{eq:exc} is feasible and at most $y$.
\end{proof}

\section{Minimal obstructions to a factor}\label{sec:critical}
Suppose no admissible $b$-factor exists. Choose an inclusion-minimal $\F\subseteq\C$ such that no $b$-factor avoids $\F$. We may have $\F=\varnothing$. For each $C\in\F$ there is a $b$-factor $W_C$ that contains $C$ and avoids every other member of $\F$. Since $b\le 2$, every vertex of $C$ has demand two and $C$ is an entire component of $W_C$. In this section we forbid only the cycles of $\F$.

Join two cycles in $\F$ whenever they share an edge. A \emph{block} consists of the union of the edges in a connected component of this auxiliary graph. We also take each edge outside the union as a singleton block. The blocks partition $E$ and may share vertices.

\begin{proposition}\label{prop:cover}
Every block on more than four vertices is a $K_{2,t}$, $t\ge3$, possibly with the edge joining the two vertices on the side of size two. In particular, every block has a vertex cover of size at most three.
\end{proposition}

We prove the proposition by comparing two witnesses. For a graph $H$ obtained by deleting vertices and edges, specify a list $P$ of remaining vertices. A \emph{signature} is the string of degrees on $P$, in the given order, of a $b$-matching in $H$ avoiding $\F$ and meeting $b$ at every vertex of $H$ outside $P$. Formally, with $\F_H=\{C\in\F:C\subseteq E(H)\}$ the set of signatures is
\[
  \left\{d_L|_P : L\subseteq E(H),\ d_L\le b|_{V(H)},\
      d_L|_{V(H)\setminus P}=b|_{V(H)\setminus P},\
      C\not\subseteq L\text{ for all } C\in\F_H\right\}.
\]
Theorem~\ref{th:exchange} applies on $H$ with $\F_H$ since the other degrees agree. The two witnesses need only give the stated degrees on $P$. They can use completely different edges elsewhere. We write $+a$ and $-a$ for steps changing the degree at $a$.

In the comparisons below, every vertex on the two cycles has demand two. To exclude a signature we complete it to a $b$-factor avoiding $\F$. When we add a path of length at least four whose internal vertices had degree zero or were deleted, any new cycle has length at least five. A path of length three also suffices when its ends were nonadjacent in the selected edge set. Indeed, any new cycle must use the entire path and return by old edges. No old forbidden cycle can occur in the completion, since the original matching on $H$ avoided $\F_H$. In the proof we write paths and cycles as strings of vertices, repeating the initial vertex at the end of a cycle.

\begin{lemma}\label{lem:six}
Two squares of $\F$ sharing an edge cannot have six vertices in their union.
\end{lemma}
\begin{proof}
Suppose $C=uabvu$ and $D=ucdvu$ are such squares, as in Figure~\ref{fig:six}. Delete $u,v$ and every edge with both endpoints in $P=(a,b,c,d)$, obtaining $H$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.45cm,y=.95cm,line width=.9pt,
  every node/.style={inner sep=1.8pt},point/.style={circle,fill=black,inner sep=1.65pt}]
\foreach \x/\y/\n/\pos in {0/1/a/above,1/1/b/above,0/0/u/left,1/0/v/right,0/-1/c/below,1/-1/d/below}
  \node[point,label=\pos:{$\n$}] (\n) at (\x,\y) {};
\draw[teal!75!black] (u)--(a)--(b)--(v);
\draw[blue!65!black] (u)--(c)--(d)--(v);
\draw (u)--(v);
\begin{scope}[xshift=4.8cm]
\foreach \x/\y/\n/\pos in {0/1/a/above,1/1/b/above,0/0/u/left,1/0/v/right,0/-1/c/below,1/-1/d/below}
  \node[point,label=\pos:{$\n$}] (\n) at (\x,\y) {};
\draw[gray,dotted] (u)--(a) (d)--(v);
\draw[teal!75!black,line width=1.5pt] (a)--(b)--(v)--(u)--(c)--(d);
\end{scope}
\end{tikzpicture}
\caption{The two witnesses give signatures $\word{0022}$ and $\word{2200}$ on $a,b,c,d$. The path on the right completes $\word{1001}$, so that signature is impossible.}
\label{fig:six}
\end{figure}

The restriction of $W_C$ gives $A=\word{0022}$. Indeed, it uses no edge from $a,b$ to $c,d$, and if it used $cd$ we could replace $uv,cd$ by $uc,vd$. The new path $cuabvd$ has length five, and its internal vertices have no other selected edges. Thus every new cycle has length at least six, giving a factor avoiding $\F$. Similarly $W_D$ gives $B=\word{2200}$.

The following signatures are impossible. In each column pair the right entry gives the edges to add, in path or cycle order.
\[
\begin{array}{c@{\quad}l@{\qquad\qquad}c@{\quad}l}
\toprule
\text{Degrees}&\text{Completion}&\text{Degrees}&\text{Completion}\\
\midrule
\word{0000}& a\,b\,v\,d\,c\,u\,a &\word{1122}& a\,u\,v\,b\\
\word{1012}& a\,b\,v\,u\,c &\word{0110}& b\,a\,u\,v\,d\,c\\
\word{0121}& b\,a\,u\,v\,d &\word{1210}& a\,u\,v\,d\,c\\
\word{1001}& a\,b\,v\,u\,c\,d &\word{2211}& c\,u\,v\,d\\
\bottomrule
\end{array}
\]
For example, for $\word{1012}$ the vertices $a,c$ need one more incidence each and $b,u,v$ need two. The path $abvuc$ supplies precisely those incidences. In the table the two paths of length three are safe because we deleted the edges inside $P$.

We also exclude $\word{1111}$. Try adding $ab$ and the path $cuvd$. A new forbidden cycle cannot contain the latter path, since $cd$ is absent even after adding $ab$. Thus if this fails, $a$ and $b$ were the ends of the same path in the old matching. Return to that matching and instead add $auc$ and $bvd$. A cycle using just the first new path would require an old path between $a$ and $c$. This is impossible since the component of $a$ has endpoints $a,b$. The same argument applies to $b,d$. A cycle using both new paths has length at least six since their endpoints are all distinct.

Apply~\eqref{eq:exc} from $A$ toward $B$ starting with $+a$. The four possible pairs of resulting signatures are
\[
(\word{2022},\word{0200}),\
(\word{1122},\word{1100}),\
(\word{1012},\word{1210}),\
(\word{1021},\word{1201}).
\]
Here the second steps are $+a,+b,-c,-d$, respectively. The middle two pairs are excluded. For the other two, the following table gives one impossible member of the resulting pair for \emph{each} possible second step. In the last column a step is followed by the impossible signature.
\[
\begin{array}{cccl}
\toprule
\text{From}&\text{Toward}&\text{First}&\text{Second step and exclusion}\\
\midrule
\word{0200}& A &-b&
 -b\ \word{0000},\quad +c\ \word{0110},\quad +d\ \word{0121}\\
\word{1021}& B &-c&
 +a\ \word{1210},\quad +b\ \word{1111},\quad
 -c\ \word{1001},\quad -d\ \word{2211}\\
\bottomrule
\end{array}
\]
For example, the last exchange with second step $-d$ gives $\word{1010}$ at the first vector and $\word{2211}$ at the other. This is where simultaneous exchange is useful. The first row rules out $\word{0200}$ in the presence of $A$, and the second rules out $\word{1021}$ in the presence of $B$. Neither remaining pair can occur.
\end{proof}

\begin{lemma}\label{lem:rest}
For distinct cycles of $\F$ sharing an edge, the following properties hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two triangles force a square of $\F$ on their union, sharing two edges with each.
\item A triangle meeting a square in an edge uses three vertices of the square.
\item Two squares on five vertices together share a path of length two.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Write the triangles as $uavu$ and $ubvu$. Delete $u,v$ and the edge $ab$ if present. The witnesses give $\word{02},\word{20}$ on $a,b$. From $\word{02}$ toward $\word{20}$ start with $-b$. The signature $\word{11}$ would allow the path $auvb$, since $ab$ is absent. Hence the second step must be $-b$ again and $\word{00}$ occurs. Inserting $uavbu$ gives a factor. The inserted square is a whole component and is the only possible new forbidden cycle. Consequently it must belong to $\F$.

(ii) Suppose instead the cycles are $uavu$ and $ucdvu$ on five vertices. Delete $u,v$ and all edges inside $(a,c,d)$. The triangle witness cannot use $cd$, since replacing $uv,cd$ by $uc,vd$ would insert the path $cuavd$ of length four. Every new cycle would have length at least five. Thus the signatures include $\word{022}$ and $\word{200}$. Start the exchange from the former toward the latter with $+a$. A second step $+a$ gives $\word{000}$ on the other side, completed by $uavdcu$. The steps $-c,-d$ give $\word{112},\word{121}$, completed by $avuc,auvd$, respectively. The pairs of endpoints $a,c$ and $a,d$ have no edge in the remaining graph. This excludes every choice.

(iii) Figure~\ref{fig:overlap} shows the two possible overlaps. If there is only one common edge, we can label the cycles $abcxa$ and $bacyb$, with common edge $ab$. Indeed, on the three common vertices each square induces a two-edge path and these paths differ. Delete $a,b,c$. On $x,y$ the witnesses give $\word{02},\word{20}$, since in each witness the three deleted vertices already use both their incidences on the witness cycle. Starting with $-y$ from the former toward the latter gives $\word{11}$ or $\word{00}$. In the first case insert $xabcy$, and in the second insert the five-cycle $baxcyb$. Both contradict the obstruction.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.02cm,y=1cm,font=\small,line width=.95pt,
   shared/.style={black,line width=1.7pt},
   first/.style={teal!85!black,line width=1.1pt},
   second/.style={blue!65!black,dash pattern=on 3.2pt off 1.65pt,line width=1.1pt}]
\coordinate (a) at (-.76,0);
\coordinate (b) at (.76,0);
\coordinate (c) at (0,1.28);
\coordinate (x) at (-1.68,1.28);
\coordinate (y) at (1.68,1.28);
\draw[first] (b)--(c)--(x)--(a);
\draw[second] (a)--(c)--(y)--(b);
\draw[shared] (a)--(b);
\foreach \pt/\pos in {a/below,b/below,c/above,x/above,y/above}
  \fill (\pt) circle(1.8pt) node[\pos,inner sep=3pt] {$\pt$};
\begin{scope}[xshift=6.9cm]
\coordinate (u) at (-1.66,.64);
\coordinate (v) at (1.66,.64);
\coordinate (i) at (0,.64);
\coordinate (j) at (0,1.55);
\coordinate (k) at (0,-.27);
\draw[first] (u)--(j)--(v);
\draw[second] (u)--(k)--(v);
\draw[shared] (u)--(i)--(v);
\foreach \pt/\pos in {u/left,v/right,i/above,j/above,k/below}
  \fill (\pt) circle(1.8pt) node[\pos,inner sep=3pt] {$\pt$};
\end{scope}
\end{tikzpicture}
\caption{Two squares on five vertices. On the left $abcxa$ and $bacyb$ share only $ab$. The path $xabcy$ completes $\word{11}$ and the cycle $baxcyb$ completes $\word{00}$. On the right $Q_{ij}$ and $Q_{ik}$ share the path $uiv$. Only the second overlap can occur in a minimal obstruction.}
\label{fig:overlap}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:cover}]
Consider a block containing at least two cycles. Each triangle in it shares an edge with a square, by Lemma~\ref{lem:rest}(i). By part (ii) it shares two edges with every square it meets in an edge. Consequently any two squares adjacent to the same triangle share an edge. For two adjacent triangles we may insert the square from part (i) between them. It follows that the squares alone are connected under edge sharing, and all vertices of the block lie on these squares.

If all squares have the same vertex set, we are done. Otherwise some two adjacent squares have different vertex sets. By Lemmas~\ref{lem:six} and~\ref{lem:rest}(iii) they share a two-edge path. Write them as
$Q_{ij}=uivju$ and $Q_{ik}=uivku$.
We claim that any further square adjacent to $Q_{ij}$ also has the form $Q_{pq}=upvqu$.

A different square on the same four vertices as $Q_{ij}$ contains the diagonals $uv$ and $ij$ of $Q_{ij}$. It uses exactly one of $ui,iv$ and thus shares just one edge with $Q_{ik}$ on five vertices, a contradiction. A square on a different set adjacent to $Q_{ij}$ replaces one vertex of $Q_{ij}$ while keeping the opposite two-edge path. Replacing $i$ or $j$ preserves the asserted form. Replacing a hub, say $v$, gives $iujzi$ for some new $z$. This square shares $iu$ with $Q_{ik}$. If $z\ne k$ the union has six vertices. If $z=k$ the union has five vertices and only one shared edge. Both are impossible.

To propagate the claim, start with the two displayed squares. As long as some square is missing, connectivity gives an edge from a square already reached to a new one. The reached square has a distinct neighbor already reached. These two reached squares have the asserted form and, since they share an edge, they have exactly one common nonhub. Relabel them as $Q_{ij},Q_{ik}$ and apply the claim. Thus all squares have the same two hubs $u,v$. Every $Q_{ij}$ has a neighbor, say $Q_{ik}$. A triangle on $u,i,j$ or $v,i,j$ would meet $Q_{ik}$ in an edge and use a vertex outside it, contrary to Lemma~\ref{lem:rest}(ii). Hence every triangle in this block uses both hubs. Every other vertex lies on a square with these hubs and therefore has both edges to them. The only possible extra edge of the block is $uv$.
\end{proof}

\paragraph{Why the number of vertices can be large.}
Start with $K_{2,t}$, $t\ge 3$, with hubs $u,v$ as in Figure~\ref{fig:unbounded}. For each of its other vertices $i$ add a private five-cycle and join $i$ to two consecutive vertices of that cycle. Take $b\equiv 2$ and forbid the $K_{2,t}$ squares. A factor uses zero or two edges from $i$ into its private cycle by parity, since the total degree at the five private vertices is ten. Both choices are possible. For the latter, replace the edge between the two neighbors of $i$ by the two edges through $i$. Exactly two vertices $i,j$ must therefore use both edges to the hubs. Their square is forced once this pair is chosen, and every pair is possible. The whole family is minimal. The stars of $u$ and $v$ still determine every selected edge in the block.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.5cm,y=1cm,
    vertex/.style={circle,fill=black,inner sep=1.65pt},line width=.8pt]
\node[vertex,label=above:$u$] (u) at (1.5,1.05) {};
\node[vertex,label=below:$v$] (v) at (1.5,-1.05) {};
\foreach \i in {0,1,2,3}{
  \node[vertex] (t\i) at (\i,0) {};
  \draw[gray] (u)--(t\i)--(v);
}
\foreach \i in {0,2}{
  \draw[teal!80!black,line width=1.35pt] (u)--(t\i)--(v);
}
\node[anchor=east] at (-.07,0) {$i$};
\node[anchor=west] at (2.05,0) {$j$};
\begin{scope}[xshift=9.6cm]
  \foreach \k in {0,1,2,3,4}{
     \node[vertex] (c\k) at ({72*\k}:1) {};
  }
  \node[vertex,label=left:$k$] (t) at (-1.9,0) {};
  \draw[gray,dashed] (c3)--(c2);
  \draw[teal!80!black,line width=1.35pt] (t)--(c3)--(c4)--(c0)--(c1)--(c2)--(t);
\end{scope}
\end{tikzpicture}
\caption{A block of unbounded order. On the left $i,j$ use both edges to the hubs. On the right a vertex $k$ distinct from $i,j$ uses both edges to its private cycle. The thick edges show one witness.}
\label{fig:unbounded}
\end{figure}

\section{A local certificate from parity inequalities}\label{sec:dual}
We use the Boolean edge constraint model studied by Kazda, Kolmogorov and Rol\'{\i}nek~\cite{KKR}, with the terminology and local values of~\cite[Section~3]{M}. An \emph{edge system} is a loopless multigraph with a bit on each edge, called a wire. Its vertices are called gates. Each end of a wire is a terminal. A gate $g$ accepts certain subsets of its terminals, called words. A global assignment chooses an accepted word at each gate so that the bits at the two ends of each wire agree.

Assume the words of a gate form an even delta-matroid~\cite{Bou}. We use Wenzel's strong exchange characterization~\cite[Theorem~1]{Wen}. The family is nonempty, its words have the same cardinality modulo two, and for two words $X,Y$ and $i\in X\triangle Y$ there is $j\in(X\triangle Y)\setminus\{i\}$ such that both
$X\triangle\{i,j\}$ and $Y\triangle\{i,j\}$ are words.
We only need values $f_g$ that are affine on accepted words. In particular if $f_g(X)=a_g+\sum_{i\in X}w_{gi}$ and $X',Y'$ are the two words obtained by the simultaneous exchange, then
\[
           f_g(X')+f_g(Y')=f_g(X)+f_g(Y).
\]
Each terminal belongs to the same number of words before and after the exchange. This verifies the exchange inequality for a valuated delta-matroid~\cite{DW} in the form used in~\cite[Section~3.1]{M}.

At a gate a test has the form $c\oplus (|X\cap S|\bmod 2)$ for a fixed subset $S$ of its terminals and $c\in\{0,1\}$. A \emph{row} $r$ consists of tests with disjoint terminal sets at each gate. Their union covers both ends of each wire or neither, and the sum of the constants $c$ is odd. Write $p_{rg}(X)$ for the number of true tests of row $r$ at $g$. Any assignment has
$\sum_g p_{rg}(X_g)$ odd, hence at least one.

\begin{theorem}[Parity certificate, {\cite[Theorem 10 and (7)]{M}}]\label{th:dual}
In a feasible edge system as above with rational affine values, fix an assignment maximizing $\sum_g f_g(X_g)$. There are finitely many rows, multipliers $\lambda_r>0$, prices $\pi_{gi}$ opposite at the two ends of each wire, and bounds $\beta_g$ such that
\begin{equation}\label{eq:dual}
 f_g(X)+\sum_{i\in X}\pi_{gi}+\sum_r\lambda_r p_{rg}(X)\le \beta_g
\end{equation}
for each gate and each accepted word. The fixed assignment attains equality at every gate and has exactly one true test in each row.
\end{theorem}

\begin{proof}[Derivation from the parity theorem]
Theorem 10 of~\cite{M} gives a finite set of rows for which the following LP has the same optimum as the edge system. Give each accepted word $X$ at $g$ a variable $y_{gX}\ge 0$. Maximize $\sum_{g,X} f_g(X)y_{gX}$ subject to
\begin{align*}
 \sum_X y_{gX}&=1 &&\text{for each gate }g,\\
 \sum_{X\ni i}y_{gX}-\sum_{Y\ni j}y_{g'Y}&=0
       &&\text{for each wire with ends }(g,i),(g',j),\\
 \sum_{g,X} p_{rg}(X)y_{gX}&\ge 1 &&\text{for each chosen row }r.
\end{align*}
Here each sum over words uses the accepted words of the indicated gate. An optimal assignment gives optimal point masses. The equality for a wire yields opposite prices, and a row yields a nonnegative multiplier. The dual minimizes $\sum_g \beta_g-\sum_r\lambda_r$ subject to~\eqref{eq:dual}, with the prices and $\beta_g$ free. Discard zero multipliers. By strong LP duality, at the optimal assignment the sum of all local slacks plus
\[
                 \sum_r\lambda_r\left(\sum_g p_{rg}(X_g)-1\right)
\]
is zero. All these terms are nonnegative, giving the two claims.
\end{proof}
We do not use laminarity of the rows. The algorithm never computes this LP or the certificate. Our LP in Section~\ref{sec:lp} has variables for local observations of a sequence of moves. The bridge between the two LPs is the next lemma.

\begin{lemma}[Local preservation]\label{lem:local}
Let $D$ be a set of gates. Give each gate in $D$ an old and a new accepted word. Suppose that any bit which changes does so identically at both ends of its wire, with both ends in $D$. Suppose also that the old words are tight in~\eqref{eq:dual} and that for each row there is at most one true test among the old words in $D$. Then
\[
             \sum_{g\in D} f_g(X'_g)\le\sum_{g\in D} f_g(X_g).
\]
In case of equality, each new word is tight and each row has the same number of true tests in $D$ as before.
\end{lemma}
\begin{proof}
Put $q_r=\sum_{g\in D}p_{rg}(X_g)$ and define $q'_r$ analogously. Each changed wire contributes twice or zero times to the change of parity. Thus $q'_r\equiv q_r\bmod 2$. Since $q_r\in\{0,1\}$, we have $q'_r\ge q_r$. Subtract the old equalities from the new inequalities and sum over $D$. The price changes cancel, giving
\[
 \sum_{g\in D}\bigl(f_g(X'_g)-f_g(X_g)\bigr)
       +\sum_r\lambda_r(q'_r-q_r)\le 0.
\]
If the first sum vanishes, all row differences vanish and all new inequalities are tight.
\end{proof}

The lemma makes no assumption that the words extend to a global assignment. In particular we need no information about the wire bits outside $D$ that stay unchanged.

\clearpage
\subsection{The edge system of a minimal obstruction}\label{sec:system}

Assume~\eqref{eq:near} and that no admissible $b$-factor exists. Fix $\F$ and its partition $\B$ into blocks as in Section~\ref{sec:critical}. We represent a block by its possible degree vectors as in the proof of~\cite[Theorem~17]{IKT}. We also have to account for the two missing units of degree. There is a gate for each $v\in V$, a gate for each $B\in\B$, and one more gate $z$ for the missing units of degree.

\begin{itemize}
\item For every $v$ incident to a block $B$ put two distinguishable wires between $v$ and $B$. Also put $b(v)$ distinguishable wires between $v$ and $z$. A vertex gate $v$ accepts exactly the words of size $b(v)$.
\item A block gate $B$ accepts a word if its counts on the pairs of wires to the vertices are the degrees of some subset of $B$ of maximum degree at most two avoiding the members of $\F$ in $B$.
\item The gate $z$ accepts the empty word and all words of size two. Set $f_z(X)=-|X|$ and set all other gate values to zero.
\end{itemize}

At a vertex gate two words of the same size permit exchanging a bit in one difference with a bit in the other difference. The same holds for two size-two words at $z$. Between the empty word and a size-two word exchange both differing bits. This proves the required property at the vertex and slack gates, including the case of a gate with only the empty word.

At a block, two words may have opposite bit changes within a pair at a vertex. If the specified bit is one of these changes, exchange the two there. Otherwise its change is a step toward the other degree vector. Apply Theorem~\ref{th:exchange} on the graph of the block and choose a differing bit for the second step. If it is at the same vertex, the two counts differ by two, so another such bit exists. In either case the two new words have the two feasible count vectors in~\eqref{eq:exc} or the two original count vectors. Every realization of a count vector allows all ways of choosing the indicated number of slots. Finally the degree sum within the block is always even and the empty edge set realizes the zero vector. This proves the even delta-matroid property.

For a matching $L$ write $h_L=b-d_L$ for its deficit vector. If $L$ avoids $\F$ and $h_L(V)\in\{0,2\}$ with $h_L\ge0$, select the first $d_{L\cap B}(v)$ wires of each pair and the first $h_L(v)$ slack wires at $v$ in a fixed order. This gives an assignment, called the canonical assignment of $L$. Conversely, given an assignment, choose any realization of the counts at each block. Their union has the required vertex degrees after accounting for the slack wires. It avoids $\F$ since each member of $\F$ lies entirely in one block. Thus the empty word at $z$ would give an $\F$-free $b$-factor. By the choice of $\F$ this is impossible, and the canonical assignment of $M$ is optimal with value $-2$.

For each block $B$ fix a vertex cover $R_B$ of size at most three. Set $R_v=\{v\}$ for a vertex gate and $R_z=\varnothing$. Given the deficit vector, the stars of $L$ on $R_g$ determine the entire canonical word at $g$. In particular, if $g=B$ then every selected edge of $B$ is reported at least once on $R_B$. We can evaluate any test at that gate from those stars, even when the test mentions many terminals.

\section{The algorithm for one augmentation}\label{sec:algorithm}

We now specify the tables and the update rule. Their construction uses only $G,b,\C$ and the given $M$ satisfying~\eqref{eq:near}. In particular the same construction applies to yes-instances, for which there need not be any obstruction.

\paragraph{Records.}
A record on $U\subseteq V$ gives a vector $0\le h\le b$ of integer deficits of sum two or zero, and one star $L_v\subseteq\delta(v)$ for each $v\in U$. Put $L_U=\bigcup_{v\in U}L_v$. A record is legal when
\begin{equation}\label{eq:legal}
 \begin{aligned}
 L_U\cap\delta(v)&=L_v,\quad |L_v|=b(v)-h(v) &&(v\in U),\\
 d_{L_U}(x)&\le b(x)-h(x) &&(x\in V),\\
 C&\not\subseteq L_U &&(C\in\C).
 \end{aligned}
\end{equation}
The second test also checks vertices outside $U$. A restriction keeps the entire vector $h$ and only the indicated stars. Legality is inherited by restrictions. When $R_g\subseteq U$, a legal record gives an accepted word at $g$ by the rule of Section~\ref{sec:system}. For a block, $L_U\cap B$ itself realizes the counts. More precisely, if $R_B\subseteq T\subseteq U$, then $L_T\cap B=L_U\cap B$. Each edge on the right is reported at its endpoint in $R_B$ by the first condition of~\eqref{eq:legal}. This also proves that the word does not depend on the other stars present in the record. At a vertex $v\in U$ we have $\sum_{B\in\B} |L_v\cap B|+h(v)=b(v)$, so the vertex word is accepted as well.

\paragraph{Moves.}
A neutral move deletes $vw$ and inserts $uv$ on distinct vertices. It changes $h$ to $h'=h-\ee_u+\ee_w$. A final move inserts $uv$ and changes $h$ to $h'=h-\ee_u-\ee_v=0$. Let $P$ denote the vertices incident to a move. On a set $U$ containing $P$, require that the deleted edge is present if there is one, the inserted edge belongs to $E$ and is absent, and the indicated changes are made in both endpoint stars. Every other incidence stays fixed. Both records must be legal. All moves start with $h(V)=2$. In particular two missing units at a single vertex permit a neutral move but cannot be filled by a single insertion in a simple graph.

\paragraph{Tables.}
For each $S\subseteq V$ of size at most six, initialize $\A_0(S)$ with just the restriction of $M$, including $h_M$. The table $\A_i$ describes possible observations after $i$ neutral moves. We use the following test for a proposed record $R'$ on $S$.
\begin{enumerate}[label=\arabic*.]
\item Choose one move of the required type and one old deficit vector $h$, consistent with the new vector in $R'$.
\item For \emph{every} $U$ with
\[
             S\cup P\subseteq U\subseteq V,\qquad |U|\le 15,
\]
there must exist a legal old record $R$ on $U$ with deficit vector $h$ such that
\begin{enumerate}[label=(\alph*)]
\item $R|_T\in\A_i(T)$ for every $T\subseteq U$ with $|T|\le 6$, and
\item the chosen move on $R$ gives a legal record on $U$ restricting to $R'$ on $S$.
\end{enumerate}
\end{enumerate}
The move and $h$ are chosen before $U$. The record on $U$ may depend on $U$. At each $i=0,\ldots,2n$ apply the test for a final move with $S=\varnothing$ and $h'=0$. If it succeeds, return yes. For $i<2n$ put all records passing the neutral test into $\A_{i+1}(S)$ for their respective sets $S$. Return no if no final test succeeds.

For reference, the following pseudocode writes $\mathrm{Pass}_i(S,R',\tau)$ for the test above, with $\tau$ specifying a neutral or final move. The sole record we test at the final step contains no stars and the zero vector.
\begin{center}
\begin{minipage}{0.94\linewidth}
\hrule\smallskip
\textbf{Decide}$(G,\C,b,M)$\quad under~\eqref{eq:near}\\[2pt]
\(\displaystyle \A_0(S)\gets\{(h_M,(M\cap\delta(v))_{v\in S})\}\) for all $|S|\le 6$\\
\textbf{for} $i=0,\ldots,2n$ \textbf{do}\\
\hspace*{1.3em}\textbf{if} $\mathrm{Pass}_i(\varnothing,(0,()),\text{final})$ \textbf{then return} yes\\
\hspace*{1.3em}\textbf{if} $i=2n$ \textbf{then return} no\\
\hspace*{1.3em}\textbf{for each} $S\subseteq V$ with $|S|\le 6$ \textbf{do}\\
\hspace*{2.6em}$\A_{i+1}(S)\gets\varnothing$\\
\hspace*{2.6em}\textbf{for each} legal record $R'$ on $S$ of deficit sum two \textbf{do}\\
\hspace*{3.9em}\textbf{if} $\mathrm{Pass}_i(S,R',\text{neutral})$ \textbf{then} insert $R'$ into $\A_{i+1}(S)$
\par\smallskip\hrule
\end{minipage}
\end{center}

\begin{theorem}\label{th:decision}
Under~\eqref{eq:near}, the table algorithm returns yes if and only if $G$ has an admissible $b$-factor.
\end{theorem}
\begin{proof}
If a factor exists, take the sequence of Lemma~\ref{lem:path}. All restrictions of its successive matchings are in the corresponding tables by induction. For each $U$ use the actual old matching restricted to $U$. The final test therefore succeeds.

Conversely, suppose no such factor exists. Take the system of Section~\ref{sec:system} and fix the certificate of Theorem~\ref{th:dual} at the canonical assignment of $M$. A record on $S$ reads a gate $g$ if $R_g\subseteq S$. We prove simultaneously for every record in $\A_i(S)$ that
\begin{enumerate}[label=\textup{(\roman*)}]
\item every gate read by the record is tight in~\eqref{eq:dual}, and
\item in each row, at most one test among the gates read by the record is true.
\end{enumerate}
Both statements hold at time zero. We first note their consequence for \emph{any} old record $R$ on $U$ passing test 2(a). Every gate read on $U$ is tight by restricting to $R_g$. If two tests in a row were true, we could restrict to $R_g\cup R_{g'}$ for their gates, possibly equal. This set has size at most six. Thus both assertions hold for all gates read on $U$ simultaneously, even if $|U|>6$.

Suppose a proposed record on $S$ passes the test. Fix its move and old deficit vector. Let $\B_p$ be the set of blocks containing the inserted edge or the deleted edge, if any. Apply test 2 with
\[
            U=S\cup P\cup\bigcup_{B\in\B_p} R_B.
\]
There are at most two such blocks, so $|U|\le 6+3+2\cdot3=15$. This choice of $U$ uses the fixed move. If the move could depend on $U$, its blocks might have covers outside $U$.

Take the old and new records on this $U$. Apply Lemma~\ref{lem:local} to the set $D$ of \emph{all} gates read on $U$. Indeed, a block count can change only at an endpoint of an edge changed within the block. The endpoint star and the block cover report exactly the same selected edges of this block at the endpoint, by~\eqref{eq:legal}. This holds before and after the move. Both gates use the first slots in the same fixed order. The same agreement holds for a changed deficit, since $z$ and the vertex gate both use the specified deficit vector. Thus both ends of each changed wire lie in $D$ and change identically.

Only $z$ contributes to the objective. A final move would raise the value by two, which is impossible. A neutral move preserves it, so all gates read on $U$ remain tight and each row keeps its number of true tests there. Restricting to $S$ proves (i) and (ii) at the next level. The induction rules out a final move at every time, independently of the bound $2n$.
\end{proof}

\paragraph{Running time.}
A star has $O((n+1)^2)$ possible values, as does the deficit vector. Summing over the sets of at most six vertices gives $O((n+1)^{20})$ entries per level. Each test can enumerate $O((n+1)^3)$ moves, since the move and $h'$ determine $h$. There are $O((n+1)^{15})$ choices for $U$ and $O((n+1)^{30})$ choices of its stars per move and set. Checking legality and looking up at most $2^{15}$ restrictions take polynomial time. We use $2n+1$ levels. This is a large polynomial, but the algorithm uses only finite sets of edges and integers of polynomial encoding length. In particular, we never have to find $\F$, list the words of a large gate or compute any dual prices.

\subsection{An LP for augmentation}\label{sec:lp}
The same proof gives a polynomial-size LP for deciding one augmentation. We use the local distribution formulation of the Sherali--Adams relaxation~\cite{SA} for finite-domain constraints~\cite[Section~3.1]{TZ}. The distributions describe a sequence of moves. For each $\ell=0,\ldots,2n$ consider a sequence with $\ell$ neutral moves and one final insertion. Use the following finite-domain variables, which we call names to distinguish them from LP variables.
\begin{itemize}
\item At each time $j=0,\ldots,\ell+1$ use one name for each star and one name for the entire deficit vector. The deficit sum is two through time $\ell$ and zero at time $\ell+1$.
\item Between consecutive times use one name for the move, including its vertices, with the type fixed by the time.
\end{itemize}
A star can take any subset of at most two incident edges, the deficit vector must be integral and between zero and $b$, and moves are chosen from the edges and ordered triples of vertices described above. For each set $I$ of at most 33 names use nonnegative LP variables $\mu_I(a)$ for its possible joint values $a$. Set $\mu_\varnothing(\varnothing)=1$ and impose
\[
           \mu_J(c)=\sum_{a:\,a|_J=c}\mu_I(a)\qquad(J\subseteq I).
\]
Set a variable to zero if any of the following checks fails on the names present.
\begin{enumerate}
\item At time zero all reported values agree with $M$ and $h_M$.
\item At any time with a reported deficit vector, the reported stars together with that vector form a legal record.
\item Whenever the move, both deficit vectors and the stars at both times on all of $P$ are reported, require the prescribed move on $P$ with the correct deficit update. Every vertex outside $P$ for which both stars and the move are reported must keep the same star.
\end{enumerate}
There are $O((n+1)^2)$ names and each domain has size $O((n+1)^3)$. Therefore the number of variables is at most $O((n+1)^{165})$. The number of nonzeros is polynomial as well, since each set has at most $2^{33}$ subsets. The coefficients are $0,\pm1$. This crude count only serves to show polynomial size.

\begin{corollary}\label{cor:lp}
Under~\eqref{eq:near}, over any linearly ordered field, an admissible $b$-factor exists if and only if at least one of these LPs is feasible.
\end{corollary}
\begin{proof}
A sequence as in Lemma~\ref{lem:path} gives point masses. Conversely, in a feasible LP each positive entry on the deficit and at most six stars through time $\ell$ belongs to the corresponding table. To see the induction step, extend a positive new entry first by the move and the old deficit, keeping positive mass. With these values fixed, for any required $U$ extend to the stars on $U$ at both times. This takes at most $2\cdot 15+3=33$ names. Marginal consistency gives a positive extension, and all its old restrictions have positive mass. The induction hypothesis and the three checks therefore give exactly the witnesses required by the table test. At the final time start with the positive entry for the zero deficit alone. We obtain a successful final test, so Theorem~\ref{th:decision} applies.
\end{proof}

One can use a single feasibility LP by taking separate copies for all $\ell$ and replacing the normalization in copy $\ell$ by $\mu^\ell_\varnothing(\varnothing)=\rho_\ell$, with $\rho_\ell\ge 0$ and $\sum_\ell\rho_\ell=1$. At least one copy has positive mass and can be normalized by dividing by $\rho_\ell$. Conversely any one feasible copy permits all others to have zero mass.

The proof uses only the existence of a positive summand in a positive finite sum of nonnegative terms and normalization by a positive mass. The LP decides existence under~\eqref{eq:near}. Our argument does not imply integrality of the marginals or give a description of the cone of feasible directions for the matching polytope.

\section{Recovering a factor and maximizing cardinality}\label{sec:recovery}

\begin{lemma}\label{lem:recover}
Given $M$ as in~\eqref{eq:near} and a positive decision, we can construct an admissible $b$-factor in polynomial time.
\end{lemma}
\begin{proof}
Process the edges of $E\setminus M$ in any order. Delete each edge if the decision remains positive. In a subgraph retain just the forbidden cycles still present. Every call to Theorem~\ref{th:decision} still has the same admissible $M$ with deficit two. Let $A$ be the set of surviving edges outside $M$. A factor still exists and every such factor contains $A$. Indeed, a factor omitting a surviving edge would already have permitted its deletion when we processed it.

Give each edge $e\in M$ a bit $x_e$ indicating whether we select it. At each vertex $v$ we require
\[
                       \sum_{e\in M\cap\delta(v)} x_e=r(v),\qquad r(v)=b(v)-d_A(v).
\]
This involves at most two bits. For each assignment with the wrong sum, add a clause excluding it.

Mark every edge of $M$ incident to a vertex $v$ with $r(v)=d_M(v)$. Every marked edge is forced. For a surviving forbidden cycle $C$, let $U_C$ consist of its unmarked edges in $M$. If a solution to the degree equations selects $C$, then $U_C$ is a matching. Indeed, selecting two edges of $M$ at $v$ implies $r(v)=2=d_M(v)$, so both edges would be marked. A triangle or square contains at most two pairwise disjoint edges. Thus we can ignore $C$ if $|U_C|>2$. Otherwise add the clause
\[
                            \bigvee_{e\in U_C}\neg x_e .
\]
All edges of $C$ outside $U_C$ are mandatory, so this clause excludes precisely the degree completions containing $C$. An empty clause would mean infeasibility. Figure~\ref{fig:clause} shows a binary clause. The resulting 2-SAT instance is satisfiable by existence of a factor, and every satisfying assignment gives such a factor.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,
   opt/.style={teal!80!black,line width=1.5pt},
   alt/.style={black!60,dash pattern=on 3pt off 2pt,line width=.9pt},
   fixed/.style={black,line width=1.25pt}]
\foreach \pref/\offset in {l/0,r/5.5}{
  \begin{scope}[xshift=\offset cm]
    \foreach \i in {0,...,5}
       \coordinate (\pref\i) at ({60*\i+30}:1.38);
  \end{scope}
}
\draw[fixed] (l0)--node[above] {$A$} (r2) (l5)--node[below] {$A$} (r3);
\draw[opt] (l0)--(l5) (l1)--(l2) (l3)--(l4) (r2)--(r3) (r0)--(r1) (r4)--(r5);
\draw[alt] (l0)--(l1) (l2)--(l3) (l4)--(l5) (r0)--(r5) (r1)--(r2) (r3)--(r4);
\foreach \pref in {l,r}
   \foreach \i in {0,...,5} \fill (\pref\i) circle (1.75pt);
\node[left=3pt] at (1.19,0) {$x$};
\node[right=3pt] at (4.31,0) {$y$};
\node at (2.75,0) {$C$};
\end{tikzpicture}
\caption{A clause in the recovery step. Both hexagons are components of $M$ with residual degree one at each vertex. The horizontal edges of $C$ belong to $A$. The solid edges on the hexagons give a degree completion with $x=y=1$, where $x,y$ are the bits of the two vertical edges of $C$. To avoid $C$ we impose $\neg x\lor\neg y$. The dashed edges show the other choice on each hexagon.}
\label{fig:clause}
\end{figure}

For completeness, we describe the implication graph algorithm of Aspvall, Plass and Tarjan~\cite{APT}. Replace a unit clause $p$ by $p\lor p$ and each clause $p\lor q$ by the implications $\neg p\to q$ and $\neg q\to p$. In the directed graph of literals no strongly connected component contains both a literal and its negation, since a satisfying assignment exists. In a topological ordering of the components, set a literal true if its component comes later than that of its negation. An implication $p\to q$ is accompanied by $\neg q\to\neg p$. Hence if $p$ is true, the component of $q$ is at least as late as that of $p$ and the component of $\neg q$ is no later than that of $\neg p$. Thus $q$ is true. This constructs a solution in polynomial time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Start with $M=\varnothing$. For each unordered pair $s,t$ of vertices, allowing repetition, with
\[
                     a=d_M+\ee_s+\ee_t\le b,
\]
test whether an admissible $a$-factor exists. This is exactly~\eqref{eq:near} with $a$ in place of $b$. On a positive answer use Lemma~\ref{lem:recover} with the same target $a$, replace $M$ by the returned factor and start again. On exhaustion of all pairs, Lemma~\ref{lem:monotone} proves optimality. Each success raises $|M|$ by one, so there are at most $n$ successes. There are $O((n+1)^3)$ calls to the decision algorithm including the deletions for recovery. Finally, the total deficit is
\[
             \sum_{v\in V}\bigl(b(v)-d_M(v)\bigr)= b(V)-2|M|.
\]
Since every summand is nonnegative, $M$ is an admissible $b$-factor precisely when $2|M|=b(V)$. If the deficit is positive, the optimality of $M$ rules out such a factor.
\end{proof}

\section{Degree lists and concave degree rewards}\label{sec:degrees}

Prescribing a list of allowed degrees at each vertex gives the general factor problem studied by Lov\'asz~\cite{Lov}. Without cycle restrictions, Cornu\'ejols~\cite{Cor} proved polynomial-time solvability when consecutive elements of each degree list differ by at most two. We allow forbidden triangles and squares and restrict all degrees to $\{0,1,2\}$.

\begin{corollary}\label{cor:lists}
Given lists $D_v\subseteq\{0,1,2\}$, we can find an admissible edge set $M$ with $d_M(v)\in D_v$ for every $v$, or decide that none exists. If all lists are intervals, we may also prescribe $|M|$. Each problem requires at most one call to the factor algorithm of Theorem~\ref{th:main} on a graph with $O(n+1)$ vertices.
\end{corollary}
\begin{proof}
Reject any empty list. Prescribe degree one at every new vertex. For $D_v=[\ell(v),b(v)]$ prescribe $b(v)$ at $v$ and add $b(v)-\ell(v)$ private neighbors. Make all these neighbors a clique. For $D_v=\{0,2\}$ prescribe two at $v$ and add two adjacent private neighbors outside the clique. These two vertices either pair together or both use $v$. If the total demand is odd, add one more vertex to the clique, with no neighbor in $V$.

Keep the original family $\C$. Every admissible factor restricts to an allowed degree vector. Conversely, extend any solution locally, filling the missing incidences of interval vertices from their private neighbors. Only unused clique vertices remain. Their number is even by the choice of total demand, so they can be paired. No selected cycle uses a new vertex.

For intervals and prescribed cardinality $k$, put $p=b(V)-\ell(V)$ and $h=b(V)-2k$. We need exactly $h$ edges from old vertices to the $p$ private neighbors. Reject unless $0\le h\le p$. Use the $p$ private neighbors without the clique edges or the parity correction. Add $p-h$ vertices adjacent precisely to the $p$ neighbors. Every factor leaves exactly $h$ neighbors for the old vertices. Conversely, any solution of size $k$ leaves exactly $p-h$ neighbors to match to the new vertices.
\end{proof}

To cover a prescribed vertex set by disjoint admissible cycles, use $\{2\}$ on that set and $\{0,2\}$ elsewhere.

Each factor query reduces to a 2-factor query. Delete vertices of demand zero and forbidden cycles through them. Reject odd total demand. Pair the vertices of demand one and join each pair by a path of length four with fresh internal vertices. In a 2-factor these vertices force every path edge. Deleting the paths restores the demands. Every cycle using a path has length at least five.

\begin{theorem}\label{th:reward}
Let $\ell,b\in\{0,1,2\}^V$ with $\ell\le b$. For each $v$ let $f_v$ be rational-valued on $\{0,\ldots,b(v)\}$ with nonincreasing successive differences. In strongly polynomial time we can maximize
\[
             \sum_{v\in V} f_v(d_M(v)) \qquad\text{subject to }\ell\le d_M\le b
\]
over admissible edge sets $M$, or decide that none exists.
\end{theorem}
\begin{proof}
Ando, Fujishige and Naitoh~\cite{AFN} give a greedy algorithm for separable convex minimization over a finite jump system. Here the interval test lets us use the delta-matroid greedy algorithm of Bouchet~\cite{Bou} and Chandrasekaran and Kabadi~\cite{CK}, also stated in~\cite[Theorem~2.7 of the preprint]{Min}.

Give $v$ a set $B_v$ of $b(v)$ slots numbered from one, with weight $w_{(v,k)}=f_v(k)-f_v(k-1)$ on slot $(v,k)$. Require the first $\ell(v)$ slots at $v$. A slot set $X$ is feasible if it contains all required slots and some admissible $M$ realizes the counts $d_M(v)=|X\cap B_v|$. For fixed counts the first $d_M(v)$ slots at each vertex maximize the weight by concavity. Their total weight is the objective less $\sum_v f_v(0)$.

Test feasibility by Corollary~\ref{cor:lists}. If the test succeeds, the feasible slot sets form an even delta-matroid. Indeed, their sizes are degree sums and hence even. For feasible $X,Y$ and $i\in X\triangle Y$ we may flip $i$ together with another $j\in X\triangle Y$ in both sets. If there is an opposite change at the same vertex, use it. Otherwise flipping $i$ is a step toward the counts of $Y$. Apply Theorem~\ref{th:exchange} and take a differing slot for the second step. If both steps concern the same vertex, its counts differ by two. Required slots never differ.

Process the remaining slots in nonincreasing order of $|w_i|$, preferring inclusion for $w_i\ge0$ and exclusion otherwise. Accept the preference whenever a feasible completion exists. With $a(v)$ slots fixed in and $c(v)$ fixed out at $v$, completion requires exactly the intervals $[a(v),b(v)-c(v)]$.

We maintain that some optimal slot set respects all decisions so far. If it disagrees with a feasible preference at $i$, exchange from this optimum toward a completion respecting the preference. The partner $j$ is undecided. The gain at $i$ is $|w_i|$ and the loss at $j$ is at most $|w_j|\le |w_i|$. Thus an optimum respects the new decision as well. If the preference is infeasible the other choice is forced.

Keep the witness from each successful test until the next success. A rejected preference forces the opposite bit, so the last witness realizes the final counts. These counts maximize the degree objective by the prefix argument. We make at most $1+b(V)-\ell(V)$ factor calls. Only the slot order and preferences depend on the rewards. Computing them requires $O(n)$ differences of input values and $O(n\log(n+1))$ comparisons, all with polynomial bit length.
\end{proof}

Taking $f_v(k)=p_vk$ allows signed edge weights induced by vertex potentials $w_{uv}=p_u+p_v$. For $p_v\ge0$, taking $f_v(k)=p_v\min\{k,1\}$ maximizes the total prize of the covered vertices. Taking $f_v(k)=-|k-a_v|$ minimizes the total deviation from target degrees. For prescribed degrees all these objectives are constant.

\paragraph{Arbitrary edge weights.}
The block structure uses minimality for prescribed degrees. If we drop a cycle constraint in a weighted instance, an improving solution may have a different degree vector for each deleted constraint. Even for fixed degrees, the completions in Section~\ref{sec:critical} need not preserve arbitrary edge weights.

\section{Two refinements of the algorithm}\label{sec:refinements}

\subsection{Fewer calls to the decision algorithm}\label{sec:fewer}
We count calls to Theorem~\ref{th:decision}, including calls during recovery. The following construction tests all possible pairs at once.

\begin{proposition}\label{prop:calls}
One call on a graph with at most $3n+1$ vertices and $m+4n$ edges decides whether an admissible $b$-matching $M$ is maximum. Starting from the empty matching, we can find a largest one using $O((n+1)^2\log(n+2))$ calls in total.
\end{proposition}
\begin{proof}
Put $x=d_M$. Add $b(v)-x(v)$ private neighbors of demand one to each vertex $v$. Join every such neighbor to a common new vertex $q$ of demand two. Keep all old demands and the forbidden family. Take $M$ together with all edges from vertices to their private neighbors. This leaves exactly two missing incidences, both at $q$.

In any factor precisely two private neighbors use $q$. If their owners are $s,t$, the old edges have degree vector $x+\ee_s+\ee_t$. Both neighbors may belong to the same vertex. Conversely, every admissible realization of such a vector at most $b$ extends to a factor by sending the two corresponding neighbors to $q$. No selected cycle passes through a private neighbor. By Lemma~\ref{lem:monotone} the test succeeds precisely when $M$ is not maximum. Recovering a factor and keeping the old edges then increases the cardinality by one.

To recover the factor, try deleting all edges outside the incumbent in one call. Keep a successful deletion. Whenever a deletion fails, bisect the set and process the two halves recursively, one after the other. Retain a singleton whose deletion fails. As in Lemma~\ref{lem:recover}, the final set $A$ of surviving edges outside the incumbent is mandatory. Every set whose deletion failed meets $A$, since otherwise a final factor would already have permitted that deletion.

On a graph with $N$ vertices and $m'$ edges we have $|A|\le N$. Sets at any one depth of the recursion are disjoint, so at most $N$ deletions fail at that depth. Each failure gives at most two further tests. The total number of deletion tests is at most
\[
                 1+2N\left\lceil\log_2\max\{1,m'\}\right\rceil .
\]
Complete the recovery by the same 2-SAT instance. Since $N\le3n+1$, $m'\le m+4n$ and at most $n$ augmentations succeed, this proves the bound.
\end{proof}

\paragraph{Concave rewards.} The same bound on the number of calls holds for Theorem~\ref{th:reward}. To see this, maintain a realizable slot set $X$ and a matching realizing it, initially both empty. Process the required slots first, insisting on inclusion, and then use the greedy order. During this procedure fix only the bits already processed. Suppose the current bit $i$ disagrees with its preferred value. By exchange, some completion respects the preference if and only if we can flip $i$ together with one later bit $j$. For a required bit, failure proves infeasibility.

For a single test of all such $j$, give each slot $a$ at $v$ a private neighbor $p_a$ of $v$. Give all new vertices demand one. If $a\notin X$, select $vp_a$ and set $z_a=p_a$. If $a\in X$, give $p_a$ a new neighbor $r_a$, select $p_ar_a$ and set $z_a=r_a$. Together with the realization of $X$ these edges saturate all demands. Now add two more vertices, one adjacent only to $z_i$ and the other to all $z_j$ for later slots $j$. This leaves deficit two. Figure~\ref{fig:slot} shows the effect of using either new vertex.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.42cm,y=1cm,font=\small,line cap=round,
   used/.style={teal!80!black,line width=1.4pt},
   free/.style={black!65,dash pattern=on 3pt off 2pt,line width=.9pt},
   dot/.style={circle,fill=black,inner sep=1.65pt},
   gap/.style={circle,fill=white,draw=black,line width=.9pt,inner sep=2.2pt}]
\begin{scope}
 \node[dot,label=above:$v$] (v) at (0,0) {};
 \node[dot,label=above:$p_a$] (p) at (1,0) {};
 \node[gap,label=above:$s$] (s) at (2,0) {};
 \draw[used] (v)--(p);
 \draw[free] (p)--(s);
 \node at (1,-.44) {$a\notin X$};
\end{scope}
\begin{scope}[xshift=6cm]
 \node[dot,label=above:$v$] (w) at (0,0) {};
 \node[dot,label=above:$p_a$] (h) at (1,0) {};
 \node[dot,label=above:$r_a$] (r) at (2,0) {};
 \node[gap,label=above:$s$] (t) at (3,0) {};
 \draw[free] (w)--(h) (r)--(t);
 \draw[used] (h)--(r);
 \node at (1.5,-.44) {$a\in X$};
\end{scope}
\end{tikzpicture}
\caption{The two ways to flip a slot $a$ at $v$. The solid edge is selected initially. Matching a new vertex $s$ to $z_a$ forces the dashed edges in place of the solid one. On the left this frees one incidence at $v$ for the original graph. On the right it consumes one.}
\label{fig:slot}
\end{figure}

In a factor the two new vertices use $z_i$ and one such $z_j$. At a previously absent slot this removes the edge to its owner. At a previously present slot this forces the edge to its owner. Every other slot keeps its status. Conversely any feasible flip extends to a factor. After a successful test recover the factor as in Proposition~\ref{prop:calls} and update $X$ and its realization. There are at most $2n$ slots and the auxiliary graph has $O(n+1)$ vertices.

\subsection{An augmentation LP on nine stars}\label{sec:nine}

A move determines the new record from the old one. We can therefore put mass on the move and the old record alone. We also allow the matching to stay put, so one time horizon suffices for all lengths.

\begin{theorem}\label{th:nine}
Under~\eqref{eq:near}, we can construct in polynomial time an LP with $O((n+1)^{26})$ variables and nonzero coefficients in total. Over any linearly ordered field, the LP is feasible if and only if an admissible $b$-factor exists.
\end{theorem}

\begin{proof}
Put $H=2n+1$. We use the legal records of~\eqref{eq:legal}. For a neutral or final move $p$, let $P_p$ be its set of endpoints. On a set containing $P_p$, write $pR$ for the updated record whenever the move is allowed on $R$. In particular, $R$ has deficit sum two and $pR$ is legal. The update commutes with restriction to any set still containing $P_p$.

Use the following nonnegative variables, one for each record in the indicated domain.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $0\le j\le H$ and $|S|\le6$, let $\mu_{j,S}$ be a probability distribution on legal records on $S$. At each time impose consistency under restriction, as in Section~\ref{sec:lp}. At time zero use the point masses on the restrictions of $M$. At time $H$ require deficit zero with probability one.
\item For $0\le j<H$, each move $p$ and each $U\supseteq P_p$ with $|U|\le9$, let $\lambda_{j,p,U}$ be a measure on records on $U$ allowing $p$. For fixed $j,p$ require consistency under every restriction to $T$ with $P_p\subseteq T\subseteq U$. The total mass of a move may be zero.
\end{enumerate}
For $|S|\le6$, project $\lambda_{j,p,S\cup P_p}$ under $R\mapsto R|_S$ and $R\mapsto(pR)|_S$, obtaining $A_{j,p,S}$ and $B_{j,p,S}$, respectively. These are linear sums of variables. Impose entrywise
\begin{equation}\label{eq:nine}
  \sum_p A_{j,p,S}\le\mu_{j,S},\qquad
  \mu_{j+1,S}=\left(\mu_{j,S}-\sum_p A_{j,p,S}\right)+\sum_p B_{j,p,S}.
\end{equation}
The difference in parentheses is the mass that stays put. If a factor exists, the sequence of Lemma~\ref{lem:path} gives point masses. After the final insertion keep the matching fixed and give all moves zero mass.

Conversely, suppose the LP is feasible. A record of positive $\mu_{j+1,S}$ mass had positive mass at time $j$ or comes from a positive entry of $\lambda_{j,p,S\cup P_p}$ for some fixed move $p$. By consistency the latter entry extends with positive mass to every $U\supseteq S\cup P_p$ of size at most nine. Every restriction of the resulting old record to $T\subseteq U$ with $|T|\le6$ has positive $\mu_{j,T}$ mass. Indeed, first project to $T\cup P_p$ and then apply the inequality in~\eqref{eq:nine}.

Assume for a contradiction that no admissible factor exists. Take the certificate at $M$ from the proof of Theorem~\ref{th:decision}. We now allow a record to read a block gate using \emph{any} vertex cover of the block of size at most three contained in the record's vertex set. By~\eqref{eq:legal} every such cover reports exactly the same selected block edges. The word is thus independent of the cover. As before, a vertex gate needs its own star and $z$ needs none.

We prove by induction on $j$ that on all gates read by any positive $\mu_{j,S}$ entry, every gate is tight and no row has two true tests. This holds at time zero. Suppose a new entry violates either assertion. Restrict it to the union $S$ of the reading sets of the one or two witnessing gates. The violation persists and the restriction still has positive mass by consistency of the $\mu$ variables. We make this restriction before choosing the move. By induction it could not have stayed put. Choose $p$ and an old record on $S\cup P_p$ as above. At least one witnessing word has changed, since otherwise the old restriction to $S$ would already violate the assertion.

Enlarge $S\cup P_p$ to a set $U$ reading every block containing a changed edge. Each such block needs at most one extra vertex by Proposition~\ref{prop:cover}. On at most four vertices the endpoints of the changed edge and at most one further vertex cover the block. In a larger block the two hubs cover it and at least one is an endpoint. If $|S|\le4$, we need at most $4+3+2=9$ vertices. Otherwise both witnesses are block gates. The cover of a changed witnessing block already meets $P_p$, and only the other affected block, if any, may need an extra vertex. Thus $|U|\le6+(3-1)+1=9$.

Take a positive extension to $U$. Both assertions hold on all gates read by the old record, since any violation would restrict to at most six stars of positive old mass. Apply Lemma~\ref{lem:local} to all gates read on $U$. Both ends of every changed wire are present and change identically, by the endpoint stars, the block covers and the common deficit vector. A final move would raise the total value by two at $z$. A neutral move preserves the value, so tightness and every row count persist. Either conclusion contradicts the proposed violation.

In particular, no final move can have positive mass at any time. Indeed, start with $S=\varnothing$ and extend to the endpoints and a cover of the affected block. The same application of Lemma~\ref{lem:local} rules out the increase at $z$. Hence the deficit sum stays two, contradicting the terminal condition.

Finally put $N=n+1$. Per time step the $\mu$ variables cost $O(N^{6+12+2})$. For a replacement $-vw+uv$ there are $O(N^3)$ triples and $O(N)$ possible deficits since $h(u)\ge1$. The three stars together have $O(N^3)$ choices since $u$ lacks a unit and $v,w$ share the selected edge $vw$. Each additional vertex with its star costs $O(N^3)$, giving $O(N^{3+1+3+3\cdot6})=O(N^{25})$. For an insertion the deficit is fixed and both endpoint stars have size at most one, giving $O(N^{2+2+3\cdot7})$. Each set has at most $2^9$ subsets. In counting marginal equations, an additional vertex without its star costs only $O(N)$, so even repeated occurrences of a smaller marginal fit the same bounds. A move entry on $U$ occurs in~\eqref{eq:nine} only for $S\subseteq U$, in at most three terms per $S$. Summing over time proves the claim.
\end{proof}

\section{Formalization in Lean}\label{sec:lean}

The Lean~4 formalization~\cite{Lean} proves Theorem~\ref{th:main}. The declaration
\begin{center}
\href{https://github.com/tmoemke/4-restricted-2-matchings-lean/blob/v1.0.0/FourRestrictedSolution.lean}{\texttt{FourRestrictedPublication.polynomial\_time}}
\end{center}
gives one deterministic multitape Turing machine. Its output consists of a bit indicating factor existence followed by the incidence vector of a largest admissible $b$-matching. When the bit is set, this matching is itself a $b$-factor.

The machine can read an explicit list of forbidden cycles or generate all squares, with or without the triangles, from the graph. The bounds on time and space are polynomial in the input length on all bit strings. For generated families and explicit lists without repetitions they are also polynomial in $n+m+1$.

The proof uses the \href{https://github.com/tmoemke/trianglefree-lean/blob/341f3b2552e00b1f947ebc34538823625f095c9d/TriangleFree/RationalCertificate.lean}{formalized parity certificate} from the weighted triangle-free problem~\cite{M}. The algorithm uses the tables of Section~\ref{sec:algorithm}. It scans ordered pairs and solves the residual Boolean constraints by eliminating incompatible assignments. Including edge deletions, it makes at most $n^3+nm$ calls to the decision algorithm. The equivalence for the LP of Section~\ref{sec:lp} over every linearly ordered field is proved separately.

\begin{table}[htbp]
\centering
\newcommand{\decl}[2]{\href{https://github.com/tmoemke/4-restricted-2-matchings-lean/blob/v1.0.0/FourRestricted/#1.lean}{\texttt{#2}}}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Result & Declaration in \texttt{FourRestricted}\\
\midrule
Degree exchange (Theorem~\ref{th:exchange}) & \decl{DegreeExchange}{degree\_exchange}\\
Block structure (Proposition~\ref{prop:cover}) & \decl{BlockCoverStructure}{block\_structure}\\
Decision (Theorem~\ref{th:decision}) & \decl{Decision}{search\_iff}\\
Augmentation LP (Section~\ref{sec:lp}) & \decl{AugmentationLP}{LP.augmentation\_iff\_field}\\
Residual 2-SAT instance (Lemma~\ref{lem:recover}) & \decl{TwoSAT}{TwoSAT.satisfies\_iff}\\
Number of calls (Section~\ref{sec:recovery}) & \decl{CallBound}{CallBound.solve\_bound}\\
\bottomrule
\end{tabular*}
\caption{Selected declarations in version~1.0.0. Each name links to its Lean source.}
\label{tab:lean}
\end{table}

Table~\ref{tab:lean} identifies the main intermediate results. To reproduce the checks, run \texttt{python3 verify.py --smoke} in the root directory of the archived release~\cite{Lean} with Lean~4.37.0. The dependency manifest fixes the versions of the imported libraries.

Sections~\ref{sec:degrees} and~\ref{sec:refinements} give further results beyond the scope of version~1.0.0. These include the degree-list and reward algorithms, the improved call bound and the LP on nine stars.

\paragraph{Use of AI.}
I used OpenAI's ChatGPT and Codex to explore the problem, develop the algorithms and proofs, search the literature, draft and edit the text and figures, and write and test the Python program in Appendix~\ref{sec:checks} and the Lean formalization.

\begingroup
\small\raggedright

\endgroup

\clearpage
\appendix
\section{An independent check of the short exchanges}\label{sec:checks}
The proof of Proposition~\ref{prop:cover} is by hand. The accompanying Python program independently generates the completions and exchanges of Lemmas~\ref{lem:six} and~\ref{lem:rest} from the cycle pairs. It assumes the degree exchange theorem and the existence of the two witnesses. To run it from the source directory, use
\begin{center}
\texttt{python3 anc/check-four-restricted.py}
\end{center}
The program uses only the Python standard library.

\paragraph{Completions.}
Delete the common vertices, and let $P$ list the private vertices of the two cycles in the orders used in the proofs. Delete the edges within $P$ except in the last case below. If a witness could lose an edge between two private vertices of the other cycle, the script finds a spanning path between them through the witness cycle. Replacing the cycle and the edge by this path preserves all degrees and creates no short cycle.

All signatures have even sum because the degrees outside $P$ are fixed and a witness has even sum on $P$. For every such $d\in\{0,1,2\}^{P}$, enumerate the subsets of the union of the cycles giving degree two at deleted vertices and degree $2-d(v)$ at each $v\in P$. To test these completions, enumerate partial pairings of vertices of degree one in $P$ by old paths. Only these paths can contribute old edges to a new cycle. A vertex of degree two in $P$ can occur internally on a path, but no new edge touches it. Use lengths two to four, allowing one as well if edges in $P$ remain. Longer paths can be represented by length four since every new cycle uses a new edge.

For each pairing try all completions disjoint from the old edges. Discard $d$ if every pairing admits a completion creating no short cycle. For the two triangles allow also the specific square we seek to force, assuming it absent from $\F$. Extra pairings that cannot arise in $G$ can only make the test more conservative.

\paragraph{Exchanges.}
For each surviving $x$ and each witness signature $y$, check both orders of the pair. Every first step must admit a second step keeping both resulting signatures in the surviving set. Discard $x$ if any check fails. By Theorem~\ref{th:exchange} this never removes a realizable signature. Iterate until a witness signature disappears. The table counts exclusions by completion and subsequent rounds of exchange.
\begin{center}
\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lccc@{}}
\toprule
Cycles & Required signatures & Direct exclusions & Rounds\\
\midrule
Two squares on six vertices & $\word{0022},\word{2200}$ & 14 & 2\\
Two triangles, square allowed & $\word{02},\word{20}$ & 2 & 1\\
Triangle and square on five vertices & $\word{022},\word{200}$ & 7 & 1\\
Two squares on five vertices, one shared edge & $\word{02},\word{20}$ & 2 & 1\\
\bottomrule
\end{tabular}
\end{center}


\begin{thebibliography}{99}
\setlength{\itemsep}{1.4pt}\setlength{\parsep}{0pt}
\bibitem{AFN} K.~Ando, S.~Fujishige and T.~Naitoh. \pub{10.15807/jorsj.38.362}{A greedy algorithm for minimizing a separable convex function over a finite jump system}. \emph{Journal of the Operations Research Society of Japan} 38 (1995), 362--375.

\bibitem{APT} B.~Aspvall, M.~F. Plass and R.~E. Tarjan. \pub{10.1016/0020-0190(79)90002-4}{A linear-time algorithm for testing the truth of certain quantified Boolean formulas}. \emph{Information Processing Letters} 8 (1979), 121--123.

\bibitem{BK} K.~B\'erczi and Y.~Kobayashi. \pub{10.1016/j.jctb.2011.08.007}{An algorithm for $(n-3)$-connectivity augmentation problem: Jump system approach}. \emph{Journal of Combinatorial Theory, Series B} 102 (2012), 565--587.

\bibitem{BV} K.~B\'erczi and L.~A. V\'egh. \pub{10.1007/978-3-642-13036-6_4}{Restricted $b$-matchings in degree-bounded graphs}. In \emph{IPCO 2010}, LNCS 6080, 43--56. Earlier version, \href{https://egres.elte.hu/tr/egres-09-12.pdf}{EGRES Technical Report 2009-12}, 2009.

\bibitem{Bou} A.~Bouchet. \pub{10.1007/BF02604639}{Greedy algorithm and symmetric matroids}. \emph{Mathematical Programming} 38 (1987), 147--159.

\bibitem{BC} A.~Bouchet and W.~H. Cunningham. \pub{10.1137/S0895480191222926}{Delta-matroids, jump systems, and bisubmodular polyhedra}. \emph{SIAM Journal on Discrete Mathematics} 8 (1995), 17--32.

\bibitem{CK} R.~Chandrasekaran and S.~N. Kabadi. \pub{10.1016/0012-365X(88)90101-X}{Pseudomatroids}. \emph{Discrete Mathematics} 71 (1988), 205--217.

\bibitem{Cor} G.~Cornu\'ejols. \pub{10.1016/0095-8956(88)90068-8}{General factors of graphs}. \emph{Journal of Combinatorial Theory, Series B} 45 (1988), 185--198.

\bibitem{CP} G.~Cornu\'ejols and W.~R. Pulleyblank. \pub{10.1016/0012-365X(80)90002-3}{A matching problem with side conditions}. \emph{Discrete Mathematics} 29 (1980), 135--159.

\bibitem{Cun} W.~H. Cunningham. \pub{10.1007/s101070100256}{Matching, matroids, and extensions}. \emph{Mathematical Programming} 91 (2002), 515--542.

\bibitem{DW} A.~W.~M. Dress and W.~Wenzel. \pub{10.1016/0893-9659(91)90075-7}{A greedy-algorithm characterization of valuated $\Delta$-matroids}. \emph{Applied Mathematics Letters} 4(6) (1991), 55--58.

\bibitem{Edm} J.~Edmonds. \pub{10.6028/jres.069B.013}{Maximum matching and a polyhedron with 0,1-vertices}. \emph{Journal of Research of the National Bureau of Standards, Section B} 69B (1965), 125--130.

\bibitem{FNW} M.~L. Fisher, G.~L. Nemhauser and L.~A. Wolsey. \pub{10.1287/opre.27.4.799}{An analysis of approximations for finding a maximum weight Hamiltonian circuit}. \emph{Operations Research} 27 (1979), 799--809.

\bibitem{Har84} D.~B. Hartvigsen. \href{https://david-hartvigsen.net/wp-content/uploads/2020/03/Thesis3.pdf\#page=27}{\emph{Extensions of Matching Theory}}. PhD thesis, Carnegie Mellon University, 1984.

\bibitem{Har99} D.~Hartvigsen. \pub{10.1007/3-540-48777-8_18}{The square-free 2-factor problem in bipartite graphs}. In \emph{IPCO 1999}, LNCS 1610, 234--241.

\bibitem{Har} D.~Hartvigsen. \pub{10.1016/j.jctb.2006.01.004}{Finding maximum square-free 2-matchings in bipartite graphs}. \emph{Journal of Combinatorial Theory, Series B} 96 (2006), 693--705.

\bibitem{Har24} D.~Hartvigsen. \pub{10.1002/jgt.23089}{Finding triangle-free 2-factors in general graphs}. \emph{Journal of Graph Theory} 106 (2024), 581--662.

\bibitem{HL} D.~Hartvigsen and Y.~Li. \pub{10.1137/090760416}{Maximum cardinality simple 2-matchings in subcubic graphs}. \emph{SIAM Journal on Optimization} 21 (2011), 1027--1045.

\bibitem{HKKK} P.~Hell, D.~Kirkpatrick, J.~Kratochv\'{\i}l and I.~K\v{r}\'{\i}\v{z}. \pub{10.1137/0401046}{On restricted two-factors}. \emph{SIAM Journal on Discrete Mathematics} 1 (1988), 472--484.

\bibitem{IKT} Y.~Iwamasa, Y.~Kobayashi and K.~Takazawa. \pub{10.4230/LIPIcs.ESA.2024.75}{Finding a maximum restricted $t$-matching via Boolean edge-CSP}. In \emph{ESA 2024}, LIPIcs 308, 75:1--75:15. Full version in \pub{10.1137/24M1713727}{\emph{SIAM Journal on Discrete Mathematics} 40 (2026), 816--835}. Theorem numbers refer to the ESA version.

\bibitem{KKR} A.~Kazda, V.~Kolmogorov and M.~Rol\'{\i}nek. \pub{10.1137/1.9781611974782.20}{Even delta-matroids and the complexity of planar Boolean CSPs}. In \emph{SODA 2017}, 307--326.

\bibitem{Kir01} Z.~Kir\'aly. \href{https://egres.elte.hu/tr/egres-01-13.pdf}{$C_4$-free 2-factors in bipartite graphs}. EGRES Technical Report 2001-13, Budapest. Manuscript dated November 25, 1999.

\bibitem{Kir09} Z.~Kir\'aly. \href{https://egres.elte.hu/qp/egresqp-09-04.pdf}{Restricted $t$-matchings in bipartite graphs}. EGRES Quick-Proof 2009-04, Budapest, 2009.

\bibitem{KST} Y.~Kobayashi, J.~Szab\'o and K.~Takazawa. \pub{10.1016/j.jctb.2012.03.003}{A proof of Cunningham's conjecture on restricted subgraphs and jump systems}. \emph{Journal of Combinatorial Theory, Series B} 102 (2012), 948--966.

\bibitem{Lov} L.~Lov\'asz. \pub{10.1007/BF01889919}{The factorization of graphs. II}. \emph{Acta Mathematica Academiae Scientiarum Hungaricae} 23 (1972), 223--246.

\bibitem{Mak} M.~Makai. \pub{10.1137/060652282}{On maximum cost $K_{t,t}$-free $t$-matchings of bipartite graphs}. \emph{SIAM Journal on Discrete Mathematics} 21 (2007), 349--360.

\bibitem{Min} N.~Minamikawa. \pub{10.1016/j.dam.2023.11.003}{Geodesic property of greedy algorithms for optimization problems on jump systems and delta-matroids}. \emph{Discrete Applied Mathematics} 344 (2024), 43--67. Preprint, \arxiv{2206.10439}.

\bibitem{M} T.~M\"omke. Weighted triangle-free 2-matchings. \arxiv{2612.28292v2}, 2026.

\bibitem{Lean} T.~M\"omke. \href{https://github.com/tmoemke/4-restricted-2-matchings-lean/tree/v1.0.0}{4-restricted 2-matchings and 2-factors in Lean}. Software, version 1.0.0. Zenodo, January 2, 2027. \href{https://doi.org/10.5281/zenodo.25884518}{doi:10.5281/zenodo.25884518}.

\bibitem{Mur} K.~Murota. \pub{10.1137/040618710}{M-convex functions on jump systems: A general framework for minsquare graph factor problem}. \emph{SIAM Journal on Discrete Mathematics} 20 (2006), 213--226.

\bibitem{Nam} Y.~Nam. \emph{Matching Theory: Subgraphs with Degree Constraints and Other Properties}. PhD thesis, University of British Columbia, 1994.

\bibitem{NT} T.~Noguchi and T.~Terao. A PTAS for square-free 2-matching. \arxiv{2612.02081v3}, 2026.

\bibitem{Pap} G.~Pap. \href{https://egres.elte.hu/tr/egres-05-13.pdf}{Alternating paths revisited II: Restricted $b$-matchings in bipartite graphs}. EGRES Technical Report 2005-13, Budapest, 2005.

\bibitem{Rus} M.~Russell. \emph{Restricted Two-Factors}. Master's thesis, University of Waterloo, 2001.

\bibitem{SA} H.~D. Sherali and W.~P. Adams. \pub{10.1137/0403036}{A hierarchy of relaxations between the continuous and convex hull representations for zero-one programming problems}. \emph{SIAM Journal on Discrete Mathematics} 3 (1990), 411--430.

\bibitem{Sza} J.~Szab\'o. \emph{Ugr\'acsok \'es a matroid parity}. Master's thesis, E\"otv\"os Lor\'and University, Budapest, 2002. In Hungarian.

\bibitem{TZ} J.~Thapper and S.~\v{Z}ivn\'y. \pub{10.1137/16M1079245}{The power of Sherali--Adams relaxations for general-valued CSPs}. \emph{SIAM Journal on Computing} 46 (2017), 1241--1279.

\bibitem{Tutte} W.~T. Tutte. \pub{10.4153/CJM-1954-033-3}{A short proof of the factor theorem for finite graphs}. \emph{Canadian Journal of Mathematics} 6 (1954), 347--352.

\bibitem{Vor} O.~Vornberger. \emph{Easy and Hard Cycle Covers}. Technical report, Universit\"at Paderborn, 1980.

\bibitem{Wen} W.~Wenzel. \pub{10.1016/0893-9659(93)90103-T}{$\Delta$-matroids with the strong exchange conditions}. \emph{Applied Mathematics Letters} 6(5) (1993), 67--70.
\end{thebibliography}
\end{document}